\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,needspace}
\usepackage[letterpaper,hmargin=1.04in,top=.82in,bottom=.84in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{17568A}
\newcommand{\papertitle}{Factorial divisor sums in residue classes}
\usepackage[colorlinks=true,allcolors=linkblue,pdfauthor={twinheterodox},
  pdftitle={\papertitle},pdfsubject={Linear independence of factorial divisor sums in arithmetic progressions}]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf{1}}
\title{\Large\bfseries\papertitle}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{December 1, 2026}
\begin{document}
\maketitle

\begin{abstract}
Let \(E\) and \(O\) be the even and odd parts of \(\sum_{n\ge1}\sigma_5(n)/n!\),
where \(\sigma_k(n)=\sum_{d\mid n}d^k\). Yu proved that \(E\) and \(O\)
are each irrational \cite[Corollary~2]{yu-parity}. Tokengrinder's theorem
gives the same conclusion for \(E+O\) and \(E-O\) \cite{tok}. We prove
that \(E-rO\) is irrational for every rational \(r\). More generally, for
every fixed integer \(k\ge0\) and modulus \(m\ge1\), the \(m\) sums of
\(\sigma_k(n)/n!\) over the residue classes, together with \(1\), are
linearly independent over \(\Q\).
\end{abstract}

\section{Can the even and odd parts cancel?}

Let \(\sigma_k(n)=\sum_{d\mid n}d^k\), with \(d\) running over the positive
divisors of \(n\). Consider the two numbers
\[
 E=\sum_{\substack{n\ge1\\ n\ {\rm even}}}\frac{\sigma_5(n)}{n!},
 \qquad
 O=\sum_{\substack{n\ge1\\ n\ {\rm odd}}}\frac{\sigma_5(n)}{n!}.
\]
Yu proved that \(E\) and \(O\) are each irrational \cite[Corollary~2]{yu-parity}.
Tokengrinder proved that \(\sum_{n\ge1}\sigma_k(n)/(c^n n!)\) is irrational
for every positive integer \(k\) and every nonzero integer \(c\)
\cite[\texttt{FactorialWeights.lean}]{tok}. At \(k=5\), the choices
\(c=1\) and \(c=-1\) give \(E+O\) and \(E-O\), respectively.
Could \(E-2O\) nevertheless be rational? The numbers \(2\sqrt2\) and
\(\sqrt2\) also have irrational sum and difference, yet the first is
twice the second. We prove that \(uE+vO\) is irrational for every rational pair
\((u,v)\ne(0,0)\).

\begin{theorem}\label{thm:main}
Fix integers \(k\ge0\) and \(m\ge1\). Put
\[
 S_{k,m}(a)=\sum_{\substack{n\ge1\\ n\equiv a\pmod m}}
              \frac{\sigma_k(n)}{n!}\qquad (0\le a<m).
\]
Then \(1,S_{k,m}(0),\ldots,S_{k,m}(m-1)\) are linearly independent
over \(\Q\). Equivalently, for every nonzero \(m\)-periodic rational
weight \(w\), the sum \(F_k(w)=\sum_{n\ge1}w(n)\sigma_k(n)/n!\)
is irrational.
\end{theorem}

Indeed, \(w(a)\) is the coefficient of class \(a\). Clearing denominators
makes all weights integral. For \(E-2O\), take \(k=5\) and give even
indices weight \(1\) and odd indices weight \(-2\).

Erd\H{o}s asked about the unweighted sum \(\sum_{n\ge1}\sigma_k(n)/n!\)
\cite[Problem~45]{erdos}. Schlage-Puchta \cite{sp} and Friedlander,
Luca and Stoiciu \cite{fls} independently proved irrationality for
\(k=3\), and Pratt treated \(k=4\) \cite{pratt}.
Han\v{c}l and Tijdeman \cite[p.~384]{ht} attribute to Oppenheim
\cite{opp} irrationality for arbitrary signs with coefficients
\(\sigma_0(n)\) or \(\sigma_1(n)\). For \(k\ge5\), Yu covers each
single class modulo \(m>k/3\) \cite{yu-class}. He also treats periodic
weights with at most one nonzero entry in some block of \(k-h\)
consecutive indices when \(h\ge2\) and \(k\ge Ch^2\) for an absolute
\(C\) \cite[Theorem~1]{yu-sparse}. His independence theorem varies \(k\)
in one class. At modulus two its range contains only \(k=5\)
\cite[Theorem~1]{yu-degree}. Here \(k\) is fixed and all classes occur.

Tokengrinder's finite differences allow an arbitrary weight at each
depth in a factorial tail, common to all tails. His argument requires
a nonzero weight at the last retained depth
\cite[\texttt{WeightedTail.lean}]{tok}. Here the term \(h\) places after
a starting index \(n\) has weight \(w(n+h)\), which also depends on \(n\).
We put all starting indices in one residue class modulo \(m\). Every tail
then sees the same weights in the same order, and we choose the class so
that the last retained weight is nonzero.

If the series were rational, the resulting combination of scaled tails
would be an integer tending to zero, so it would eventually vanish.
After rescaling, the remaining sum would have mean zero on every
subprogression. Following Tokengrinder \cite[\S\S6--7]{tok}, we choose
two subprogressions on which exactly one shifted term has different
means. That term carries the nonzero weight we chose.

\section{What rationality makes integral}\label{sec:tails}

Write \(M=\max_n|w(n)|\) and define the factorial-scaled tail
\[
 T(n)=n!\sum_{h\ge1}\frac{w(n+h)\sigma_k(n+h)}{(n+h)!}.
\]
If \(F_k(w)=u/v\), then \(T(n)\) is an integer for \(n\ge v\), since
\(n!F_k(w)\) and each of the first \(n\) scaled summands are integers.
This use of factorial tails occurs, for example, in \cite[p.~456]{sp}.
Throughout, \(\sigma_k(x)\le 2x^{k+1/2}\), since the divisors of \(x\)
come in pairs about \(\sqrt{x}\). In particular all our series converge
absolutely.

The case \(k=0\) is already covered by Oppenheim's criterion, as stated
in \cite[Lemma~2.2]{ht}. For a direct proof, the first term of the
tail is \(O(Mn^{-1/2})\) and the ratios of successive majorants
\(2M(n+h)^{1/2}n!/(n+h)!\) are at most \(1/2\) for large \(n\).
Hence \(T(n)\to0\), and rationality gives \(T(n)=0\) for all sufficiently large \(n\).
Subtracting successive tails in
\((n+1)T(n)=w(n+1)\sigma_0(n+1)+T(n+1)\) shows that \(w\) vanishes
eventually. A nonzero periodic weight cannot do so. In the rest of
the proof let \(k\ge1\).

We expand the first \(k+1\) terms of the tail with an error \(o(1/n)\),
since we shall later multiply the error by a quantity proportional to \(n\).
For \(0\le j\le i\le k\), let \(c_{ij}\) be the coefficient of
\(z^{i-j}\) in \(\prod_{h=1}^{j}(1-hz)^{-1}\), with the empty
product equal to \(1\). In particular \(c_{jj}=1\). For \(x=n+j+1\),
expansion in \(1/x\) gives
\[
 \frac{n!}{(n+j+1)!}
  =\frac{1}{x(x-1)\cdots(x-j)}
  =\sum_{i=j}^{k}\frac{c_{ij}}{x^{i+1}}+O_k(x^{-k-2}).
\]
Consequently
\begin{equation}\label{eq:expansion}
 T(n)=\sum_{j=0}^k w(n+j+1)
        \sum_{i=j}^k c_{ij}\,
        \frac{\sigma_k(n+j+1)}{(n+j+1)^{i+1}}
        +O_k(Mn^{-3/2}).
\end{equation}
Indeed, multiplying each displayed remainder by \(M\sigma_k(x)\)
costs \(O_k(Mn^{-3/2})\). The first omitted summand at \(h=k+2\)
has the same bound. For all larger \(h\) the ratio of successive
majorants \(2M(n+h)^{k+1/2}n!/(n+h)!\) is at most
\(2^{k+1/2}/(n+h+1)\), hence at most \(1/2\) for large \(n\).
The argument applies to every choice of signs.

The divisor \(x\) itself gives
\(\sigma_k(x)/x^{i+1}\ge x^{k-i-1}\ge1\) for \(i<k\).
At \(i=k\) the divisor bound above gives
\(\sigma_k(x)/x^{k+1}\le 2/\sqrt{x}\).
Once all orders \(i<k\) cancel in a fixed integer combination of tails,
what remains tends to zero as the starting indices grow. If the series
is rational, the combination is eventually an integer and hence zero.

\Needspace{8\baselineskip}
\section{Making the weights agree}\label{sec:grid}

For \(k=5\), the first term of a tail with \(w(n+1)\ne0\) already has
magnitude at least \((n+1)^4\). To obtain a small integer we shall
combine \eqref{eq:expansion} at several starting points \(n_e\).
For each \(n_e\) we choose a multiplier \(p_e\) and write the rescaled
argument as \(p_e(n_e+j+1)=N+s_{e,j}\), where \(N\) runs along an
arithmetic progression. At depth \(j<k\), varying one coordinate of
\(e\) keeps this product fixed. For \(i<k\) the remaining factor
\(p_e^{i+1}\) is a polynomial of degree at most \(k\) in that
coordinate, so its finite difference of order \(k+1\) vanishes.

For \(k=1\) and period \(3\), take \(n_p=(N-t)/p\) for
\((p,t)=(13,0),(19,6),(25,12)\). Prescribe \(N\equiv t\pmod {p^2}\)
for each pair. All three starting points are congruent to \(N\) modulo \(3\).
At depth \(j=0\) one has \(p(n_p+1)=N+13\) and \((p,n_p+1)=1\).
Multiplying each tail by \(\sigma_1(p)\) makes its first divisor sum
equal to \(\sigma_1(N+13)\) by multiplicativity. Form the combination
\(14T(n_{13})-40T(n_{19})+31T(n_{25})\), using coefficients \(1,-2,1\)
times \(\sigma_1(p)\). The lower order disappears because its common
factor \(w(N+1)\sigma_1(N+13)/(N+13)\) is multiplied by
\(13-2\cdot19+25=0\).
At \(j=1\) the shifts \(2p-t\) are \(26,32,38\), each occurring once.
We choose the smallest, \(26\), and prescribe \(N\bmod 3\) so its weight
\(w(N+2)\) is nonzero.
In the example, each step adds \(6\) to both \(p\) and \(t\), keeping
\(p-t\) fixed. At each early depth \(j\) the shift is \((j+1)p-t\), so
we give that depth its own coordinate along which \(t\) increases by
\(j+1\) times the increase in \(p\).

Choose an integer \(r\) with \(w(r+k+1)\ne0\).
Let \(e=(e_0,\ldots,e_{k-1})\) run over \(\{0,\ldots,k+1\}^k\),
with coordinate \(e_a\) assigned to depth \(a\).
Set \(b=k+2\), \(F=b^k-1\), and put
\[
 I_e=\sum_{a=0}^{k-1}e_a b^a,\qquad
 J_e=\sum_{a=0}^{k-1}(a+1)e_a b^a,\qquad
 D=mF!,\qquad B=1+kDF .
\]
Set \(p_e=B+DI_e\) and \(t_e=DJ_e\). The factor \(m\) in \(D\)
gives \(p_e\equiv1\) and \(t_e\equiv0\pmod m\). The factor \(F!\)
makes the \(p_e\) pairwise coprime. Indeed, each is coprime to \(D\), and a prime
dividing both \(p_e\) and \(p_f\) for \(e\ne f\) would divide
\(|I_e-I_f|\), a positive integer at most \(F\), and hence divide \(D\).
We chose \(B\) larger than every offset, since \(0\le t_e\le kDF<B\).

By the Chinese remainder theorem there is a progression \(N=A+Qv\),
\(v\ge0\), with \(A>0\), \(Q=m\prod_e p_e^2\), on which
\[
 N\equiv r\pmod m,\qquad N\equiv t_e\pmod {p_e^2}\quad\text{for all }e .
\]
For large \(N\), \(n_e=(N-t_e)/p_e\) is positive, divisible by \(p_e\),
and congruent to \(r\) modulo \(m\). Thus the weight at depth \(j\)
in \emph{each} of these tails is \(w(r+j+1)\).
Put \(s_{e,j}=(j+1)p_e-t_e>0\), so
\begin{equation}\label{eq:shifts}
 p_e(n_e+j+1)=N+s_{e,j},\qquad
 s_{e,j}=(j+1)B+D\sum_{a=0}^{k-1}(j-a)e_ab^a.
\end{equation}
For \(j<k\), the coefficient of \(e_j\) in \eqref{eq:shifts} is zero.
For \(j=k\), all the coefficients are positive, so only \(e=0\)
attains the minimum \(s_*=(k+1)B\) in that row. Earlier rows
have other shifts because \(s_{e,j}\equiv j+1\pmod D\) and \(D>k\).
These are the two features of the unweighted grid
\cite[\S8]{tok} we shall use.

Give its vertices the integer weights
\(\lambda_e=\prod_{a=0}^{k-1}(-1)^{e_a}\binom{k+1}{e_a}\).
Suppose \(F_k(w)\) is rational. Then
\(U(N)=\sum_e\lambda_e\sigma_k(p_e)T(n_e)\) is eventually an integer.
For \(0\le j\le k\), we have \(j+1\le F\), so \(j+1\) divides \(D\).
Thus \(p_e\) is coprime to \(n_e+j+1\), which is congruent to \(j+1\)
modulo \(p_e\). Multiplicativity of \(\sigma_k\) gives the exact rescaling
\[
 \sigma_k(p_e)\frac{\sigma_k(n_e+j+1)}{(n_e+j+1)^{i+1}}
 =p_e^{i+1}\frac{\sigma_k(N+s_{e,j})}{(N+s_{e,j})^{i+1}} .
\]
We now apply Tokengrinder's weighted cancellation \cite{tok}.
For \(j\le i<k\), vary \(e_j\) alone. Both \(s_{e,j}\) and \(w(r+j+1)\)
stay fixed. The alternating binomial
sum of \(p_e^{i+1}\) is zero, since \(p_e\) is affine in \(e_j\)
and \(i+1\le k\). This removes exactly the lower orders of
\eqref{eq:expansion}.

Write \(\rho_k(x)=\sigma_k(x)/x^k=\sum_{d\mid x}d^{-k}\), and set
\(C_{e,j}=\lambda_e p_e^{k+1}c_{kj}w(r+j+1)\). The surviving terms give
\begin{equation}\label{eq:integer}
 U(N)=\sum_{e,j} C_{e,j}\frac{\rho_k(N+s_{e,j})}{N+s_{e,j}}
           +O_{k,m,w}(N^{-3/2}).
\end{equation}
The sum runs over all vertices and \(0\le j\le k\).
The error estimate uses that the grid is fixed and \(n_e\sim N/p_e\).
As \(\rho_k(x)\le2\sqrt{x}\), this integer tends to zero. It is
therefore exactly zero for all sufficiently large \(N\) on our
progression. Multiply \eqref{eq:integer} by \(N\). Replacing each
\(N/(N+s_{e,j})\) by \(1\) costs \(O_{k,m,w}(N^{-1/2})\) in total.
We have proved that rationality forces
\begin{equation}\label{eq:forced}
       \sum_{e,j} C_{e,j}\rho_k(N+s_{e,j})\longrightarrow0
       \qquad(N=A+Qv,\ v\longrightarrow\infty).
\end{equation}
The shift \(s_*\) occurs only once, so its coefficient is
\(C_{0,k}=B^{k+1}w(r+k+1)\ne0\).

\section{Detecting one shift with a fresh prime}\label{sec:means}

To contradict \eqref{eq:forced}, choose a fresh prime and compare two
subprogressions. On one it divides none of the shifted arguments. On
the other it divides exactly the argument with shift \(s_*\).
The resulting change in the mean of the divisor sum is explicit.
We include the argument from \cite[\S\S6--7]{tok} to show why it
also applies to a signed sum on our prescribed progression.

For fixed \(q,a\ge1\), the mean of \(\rho_k(qv+a)\) over \(0\le v<X\)
has limit
\begin{equation}\label{eq:mean}
 \mu(q,a)=\sum_{\substack{d\ge1\\(d,q)\mid a}}\frac{(d,q)}{d^{k+1}}
 \ \ge 1 .
\end{equation}
Indeed, the density of solutions of \(d\mid qv+a\) is \((d,q)/d\)
if \((d,q)\mid a\), and zero otherwise. The number of solutions is
at most \((qX+a)/d\), by counting the distinct positive multiples of
\(d\) up to \(qX+a\). Thus the average contribution of \(d\) is
at most \((q+a)/d^{k+1}\) for \(X\ge1\). This summable bound justifies
passing the limit through the sum, including when \(k=1\).

If \(\ell\) is a prime coprime to \(q\) and \(a'\equiv a\pmod q\), then
\begin{equation}\label{eq:prime}
 \mu(q\ell,a')=\mu(q,a)
       \big(1-\ell^{-(k+1)}+\one_{\ell\mid a'}\,\ell^{-k}\big).
\end{equation}
In \eqref{eq:mean} the terms for \(\ell\nmid d\) are unchanged.
Those for \(\ell\mid d\) have total \(\ell^{-(k+1)}\mu(q,a)\)
before refinement, by writing \(d=\ell d'\) and using \((\ell,q)=1\).
After refinement each such term is multiplied by \(\ell\) if
\(\ell\mid a'\), and is zero otherwise. This gives \eqref{eq:prime}.

Now choose a prime \(\ell\) coprime to \(Q\) and larger than every
\(s_{e,j}\). Within \(N=A+Qv\) take the two subprogressions
\(N\equiv0\pmod\ell\) and \(N\equiv-s_*\pmod\ell\).
If \eqref{eq:forced} held, its left side would have mean zero along
both. By \eqref{eq:prime} the second mean minus the first is
\[
          C_{0,k}\,\ell^{-k}\,\mu(Q,A+s_*)\ne0 .
\]
Only the distinguished shift contributes to this difference.
Together with the case \(k=0\) in Section~\ref{sec:tails}, this
contradiction proves Theorem~\ref{thm:main}.

Returning to \(uE+vO\), put \(k=5\), \(m=2\) and take \(w\) to be
\(u\) on even indices and \(v\) on odd ones. The last weight is
\(w(r+6)=w(r)\), so either nonzero coefficient supplies the required
starting class. This proves irrationality for every \((u,v)\ne(0,0)\)
in \(\Q^2\), including \(E-2O\).
For every integer \(k\ge0\), write \(f_k(z)=\sum_{n\ge1}\sigma_k(n)z^n/n!\).
Then \(f_k(1)\) and \(f_k(-1)\) are the sum and difference of the
two residue-class sums modulo \(2\). This change of variables has
determinant \(-2\), so \(1,f_k(1),f_k(-1)\) are linearly independent
over \(\Q\).

\section*{Verification}
Two collaborating AI reviewers independently checked the proof and
exposition of the 1 December 2026 draft. A separate audit checked the
signed tail estimates and the progression means down to \(k=1\), and
reproduced all 72,030 degree-five cancellations using binomial polynomials.
The program \texttt{checks/check\_grid.py} in the source directory
checks these cancellations, verifies that only the zero vertex attains
the minimum in the final row, and tests the period-three example and
840 finite divisibility densities.

\end{document}